\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst,needspace}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false,
linktoc=all]{hyperref}
\hypersetup{pdfauthor={Ziming Wang},
pdftitle={Prime pairs in convex cocompact orbits and continued fractions with bounded digits}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Q}{\mathbb Q}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Prime pairs in convex cocompact orbits\\[2pt]and continued fractions with bounded digits}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We count simultaneous prime values, up to sign, of two integral affine forms
with independent linear parts on a primitive row orbit of a Zariski dense convex
cocompact subgroup of $\mathrm{SL}_2(\mathbb Z)$ of critical exponent
$0.998\le\delta<1$. If at every modulus one row
makes both values units, the count in a Frobenius ball of radius $T$
is asymptotic to a positive constant times $T^{2\delta}/(\log T)^2$.
For the coordinate pair this proves the conjecture of Bourgain, Gamburd and
Sarnak \cite[Conjecture~2]{BGS06} in this range. We also count reduced fractions
with prime numerator and denominator and partial quotients at most $A$, for each
fixed $A\ge310$. The set of infinite expansions with this digit bound and infinitely
many such convergents has the Hausdorff dimension of the full
continued fraction Cantor set and zero Hausdorff measure at that dimension.
\end{abstract}
\begingroup
\small
\setlength{\baselineskip}{11.5pt}
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $b_0$ be a primitive integral row and $\Gamma$ a non-elementary subgroup
of $\SL_2(\Z)$. Can both entries of $b_0g$ be prime in absolute value for a
Zariski dense set of rows in $b_0\Gamma$? For every integer $l\ge2$, one
must be able to make both entries units modulo $l$ with a single $g$.
Otherwise all prime pairs lie on finitely many lines, since one entry
must be a signed prime divisor of $l$.

Bourgain, Gamburd and Sarnak \cite[Conjecture~2]{BGS06} conjectured that
this local condition suffices. Transposing both the group and the vectors
in their column formulation gives the row formulation of
\cite[Conjecture~1.3]{BGS10}. Their more general prediction concerns
products of irreducible functions on an algebraic group
\cite[Conjecture~1.4]{BGS10}. For the quantitative question with a norm
cutoff on the group, see \cite[after Theorem~2]{BGS06} and \cite[p.~258]{BGS11}.

The affine sieve gives an upper bound for simultaneous primality and a lower
bound for products with a bounded number of prime factors
\cite[Theorems~1.6 and~1.7]{BGS11}. See also the orthogonal group setting
of Sarkar \cite[Theorem~1.6]{Sar}. For finitely generated free subgroups
without parabolics, Bourgain and Kontorovich \cite{BK} prove a power saving
for the exceptional set of a single linear projection when the critical
exponent is sufficiently close to one. Their range of exponents is wider
than ours. Even if each coordinate separately represents almost every
locally admissible prime, the matrices realizing the two coordinates
may be different. We need an estimate that keeps the two weights on the same
group element.

For rationals with bounded partial quotients the corresponding
pair consists of the numerator and denominator. Hensley
\cite[Theorem~1 and Corollaries~1 and~2]{Hensley} proved equidistribution
at fixed moduli in denominator order, including a matrix version with
prescribed initial and final words. Magee, Oh and Winter
\cite[Theorems~2 and~11]{MOW} obtained a power saving in norm balls with
polynomial dependence on moduli avoiding finitely many primes.
The congruence estimates in \cite{WCF} concern norm and trace cutoffs
and have applications to squarefree discriminants. Here we require both
entries of the row to be prime. We count fractions up to a given
denominator, leaving open the question of prescribing an individual
prime denominator and requiring a prime numerator.
David, Kim, Mor and Shapira \cite{DKMS} proposed a prime numerator
version of Zaremba's conjecture and asked about the associated count
over denominators. Their conjecture prescribes each denominator and
uses a digit bound of five. Our theorem concerns an aggregate count
with both entries prime and a larger fixed alphabet.

\subsection{Main results}
Fix a nonsingular integral matrix $V=(v_1,v_2)$ with columns $v_i$,
and fix shifts $u_1,u_2\in\Z$. Write
$$
L_i(g)=b_0g v_i,\quad F_i(g)=L_i(g)+u_i,\quad \Delta=|\det V|.
$$
Let $\|g\|=(\Tr(gg^{\mathsf t}))^{1/2}$ be the Frobenius norm. Denote
by $N(T)$ the cardinality of $B_T=\{g\in\Gamma:\|g\|\le T\}$ and by
$\pi(T)$ the number of $g\in B_T$ for which both $|F_i(g)|$ are primes.
We call the pair admissible if
\begin{equation}\label{eq:admiss}
\text{for every }l\ge2\text{ there is a }g\in\Gamma
\text{ with }\gcd(F_1(g)F_2(g),l)=1 .
\end{equation}
The critical exponent $\delta$ is the abscissa of convergence of
$\sum_{g\in\Gamma}\exp(-s\,\operatorname{dist}(i,gi))$ on the hyperbolic plane
of curvature $-1$.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:prime}
Let $\Gamma<\SL_2(\Z)$ be finitely generated, Zariski dense and of infinite
index, with no nonidentity unipotent elements. Suppose
\begin{equation}\label{eq:delta}
0<e_0=1-\delta\le1/500.
\end{equation}
If \eqref{eq:admiss} holds, then
\begin{equation}\label{eq:main}
\pi(T)=(\mathfrak S+o(1))\,\frac{N(T)}{(\log T)^2},\quad
N(T)=(c_\Gamma+o(1))T^{2\delta},
\end{equation}
where $c_\Gamma>0$ and the positive constant $\mathfrak S$ is given by \eqref{eq:constant}.
The proportion of the counted matrices lying in any fixed proper algebraic
subset of $\SL_2$ tends to zero. Their rows $b_0g$ are Zariski dense in
the plane. If \eqref{eq:admiss} fails, only finitely many matrices give
prime pairs.
\end{theorem}

This paper supersedes the first version of \emph{Prime pairs in convex
cocompact orbits of large critical exponent} \cite{W1}. That version
treated $V=I$, $u_1=u_2=0$ and $1-\delta\le4\cdot10^{-7}$.
Theorem~\ref{thm:prime} extends both the range and the pair of forms.
The two results on continued fractions below are also new to this version.
The group hypotheses exclude parabolics and the independence of the two
columns excludes parallel translates of a single form. The groups in
\cite{BK} include examples with $\delta$ arbitrarily close to one.
For the coordinate pair, $b_0=(1,1)$ gives admissibility in each example
by taking the identity.

Write $G_l=\SL_2(\Z/l\Z)$ and $\Gamma_l$ for the image of $\Gamma$ in $G_l$.
At level one both groups are trivial.
Choose a multiple $m$ of $6\Delta$ such that the closure of $\Gamma$
in $\SL_2(\widehat\Z)$ contains the principal kernel at level $m$.
We give a proof of existence in Section~\ref{sec:closure} using
the conductor bound below. For strong approximation in general
see \cite{MVW}. Call $A\in\Gamma_m$ good if $F_1(A)F_2(A)$
is a unit modulo $m$. With $a_m$ the number of good classes,
\begin{equation}\label{eq:constant}
\mathfrak S=\frac{a_m}{|\Gamma_m|} C_m,\quad
C_m=\left(\frac m{\varphi(m)}\right)^2
\prod_{p\nmid m}\frac{p^2}{p^2-1}
\left(1-\frac{\mathbf1_{p\nmid u_1u_2}}{(p-1)^2}\right).
\end{equation}
For $p\nmid m$, a uniform element of $G_p$ gives a uniform nonzero
row $b_0gV$ modulo $p$. Translation omits just the point $(u_1,u_2)$,
so there are $(p-1)^2-\mathbf1_{p\nmid u_1u_2}$ favorable rows.
Each local factor is positive and equals $1+O(p^{-2})$.
Starting from any good class, the kernel condition and the Chinese
remainder theorem allow us to prescribe favorable rows at any finite
set of additional primes, proving \eqref{eq:admiss}. Conversely take
$l=m$. On adjoining a new prime $p$ to $m$, the good proportion is
multiplied by $((p-1)^2-\mathbf1_{p\nmid u_1u_2})/(p^2-1)$, exactly
compensating for the change in $C_m$. Raising a prime exponent at
$m$ changes neither quantity.

For the coordinate pair the parenthetical factor in the product is one.
This factor remains one if only one shift vanishes, although $a_m$ may change. If both shifts are
nonzero, the omitted point can itself have two unit coordinates. Accounting
for this point is also necessary when averaging characters in the proof.

For an integer $A\ge2$ let $D_A(T)$ count coprime pairs $0<a<q\le T$
for which the canonical continued fraction of $a/q$ has every digit
at most $A$. Here the last digit must be at least two. Let $P_A(T)$
count the pairs for which $a$ and $q$ are both prime. Write $\delta_A$
for the Hausdorff dimension of the continued fraction Cantor set on
the alphabet $\{1,\ldots,A\}$.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:cf}
For fixed $A$ with $\delta_A\ge0.998$, in particular for every fixed
$A\ge310$, there is a constant $c_A>0$ such that
$$
P_A(T)=(\zeta(2)+o(1))\,\frac{D_A(T)}{(\log T)^2},\quad
D_A(T)=(c_A+o(1))T^{2\delta_A}.
$$
\end{theorem}

The bound $310$ is sufficient. We make no assertion about the smallest
digit bound for which the prime asymptotic holds.
Let $\mathcal C_A$ be the Cantor set of infinite continued fractions
with digits in $[1,A]$, and let $\mathcal P_A$ consist of those
points for which infinitely many convergents have prime numerator
and prime denominator. The finite words here may end in one.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:infinite}
For every fixed $A$ with $\delta_A\ge0.998$, the set $\mathcal P_A$
is a dense $G_\delta$ in $\mathcal C_A$, and
$$
\dim_H\mathcal P_A=\delta_A,\quad
\mathcal H^{\delta_A}(\mathcal P_A)=0 .
$$
\end{theorem}

\subsection{Organization}
After factoring the group elements in Section~\ref{sec:geometry}, we
prove a cancellation estimate for two bounded weights in
Section~\ref{sec:two-weights}. A small Fourier transform is needed on
only one coordinate. The proof compares two projected Fourier measures
and counts coincidences of their frequencies. Section~\ref{sec:green}
uses separate cutoffs for the denominators of the additive frequencies
and the heights of zeros in a variant of Green's prime model \cite{Green}.
Section~\ref{sec:conductor} separates the real powers using five factors
and estimates the resulting sums on finite spaces of rows.
Section~\ref{sec:mainterm} evaluates the local averages and passes to balls.
Sections~\ref{sec:cf} and~\ref{sec:infinite} treat finite fractions
and infinite expansions, respectively.

\subsection{Notation}
Throughout the group argument we impose the hypotheses on $\Gamma$
and $\delta$ in Theorem~\ref{thm:prime}. We use the following conventions.
\begin{itemize}
\item Write $e(t)=\exp(2\pi i t)$ and $\mathbb T=\R/\Z$ with probability
measure. For a sequence $f$ supported in a fixed multiple of $[-T,T]$ use
$\widehat f(\theta)=T^{-1}\sum_{n\in\Z} f(n)e(n\theta)$.
We write $\E$ for normalized averages.
\item Write $U\ll V$ or $U\lesssim V$ if $|U|\le CV$ and $U\sim V$ for
two-sided bounds by constant multiples. Constants may depend on the group,
the initial row, affine forms, fixed test functions and the fixed level $m$. Any dependence
on a growing modulus will be displayed. Logarithms are natural.
\item We use $(j,k)$ and $[j,k]$ for the greatest common divisor and least
common multiple of positive integers. The functions $\mu$ and $\varphi$
are the M\"obius and Euler totient functions.
\item A factor $T^{o(1)}$ in an upper bound permits a loss $C_\varepsilon
T^\varepsilon$ for every $\varepsilon>0$. We write $\mathbf1_E$ for an
indicator and $\Lambda'(n)$ for $\log n$ on positive primes and zero elsewhere.
\item For a fixed $W\in C_c^\infty(M_2(\R)\setminus\{0\})$ and a good class $A$, write
$w_A(g)=W(g/T)\mathbf1_{g\equiv A\bmod m}$ and $M_A=\sum_{g\in\Gamma}w_A(g)$.
The letter $A$ denotes a digit bound in the continued fraction sections.
\end{itemize}
For radial $W$ the weighted form of our main estimate is
\begin{equation}\label{eq:shell}
\sum_g w_A(g)\Lambda'(|F_1(g)|)\Lambda'(|F_2(g)|)
= C_m M_A+o(T^{2\delta}).
\end{equation}
We first work on parts of the support where $b_0xv_i$ have prescribed
signs and their absolute values are bounded away from zero. Complex powers
are evaluated only on the support. We recombine the parts before using
fixed-level counts.

\section{Hyperbolic geometry and factorization}\label{sec:geometry}
\subsection{Fixed congruence classes}
A noncentral element of trace $-2$ has a nonidentity unipotent square.
Thus the image of $\Gamma$ in $\mathrm{PSL}_2(\R)$ has no parabolics.
It is a finitely generated non-elementary Fuchsian group, hence geometrically
finite and, in the absence of parabolics, convex cocompact.

For a fixed positive integer $l$ and $B\in\Gamma_l$ we use
\begin{equation}\label{eq:count}
\#\{g\in B_T:g\equiv B\bmod l\}
=\left(\frac{c_\Gamma}{|\Gamma_l|}+o_l(1)\right) T^{2\delta}.
\end{equation}
This is the hyperbolic orbit count of Lax and Phillips \cite{LP} for
$\delta>1/2$. See also \cite{BKS} for sector counts and \cite{LO} for
the two-center formula. We explain why every class has the same constant,
including when $-I\in\Gamma$.

By passing to $[3,l]$ and summing over the equally many lifts of each class,
we may assume $3\mid l$. Then the kernel $\Gamma(l)$ of reduction acts
without torsion and injects into the projective group. Indeed a torsion
element $I+3D$ has trace $2-9\det D$ in $[-2,2]$, hence trace two and
is the identity. This finite-index subgroup is convex cocompact with the
same critical exponent and limit set as $\Gamma$. On the plane of
positive definite real symmetric matrices of determinant one, use the
action $g\cdot p=gpg^{\mathsf t}$. The ball condition is
$$
2\cosh\operatorname{dist}(I,g\cdot I)=\|g\|^2\le T^2.
$$
For $g\in\Gamma(l)g_0$ this counts translates of $g_0\cdot I$ in a
ball about $I$ of radius $\operatorname{arcosh}(T^2/2)=2\log T+o(1)$.
Each translate is counted once because the kernel acts freely.

In the two-center orbit formula of Lim and Oh \cite[Theorem~1.1]{LO},
take both boundary sets to be the full circle. The Bowen--Margulis--Sullivan
measure is finite by convex cocompactness. We can use a conformal density
for the original group, since its restriction is a density of the same
dimension for $\Gamma(l)$. Its total masses at $g_0\cdot I$ and $I$ agree
by equivariance. Equivalently, the normalized positive ground state on
the cover is invariant under deck transformations by simplicity and
positivity. Hence the leading term is independent of $g_0$. Summing first
over all classes identifies the constant with the total ball constant
divided by $|\Gamma_l|$. Here we need no uniformity in $l$. Partial summation
gives the same class proportions on smooth radial annuli.

\subsection{The two coordinate sizes}
The convex hull of the limit set is at bounded distance from the orbit of
$I$. It follows that the limit set contains no rational direction.
Otherwise an integral matrix of determinant one could move such a direction
to infinity in the upper half-plane. The translated hull would then contain a
geodesic ray of unbounded height. All points of the translated orbit have
height at most one, since $\Im(gi)=1/(g_{21}^2+g_{22}^2)$ for integral
$g$ of determinant one. The logarithm of height is $1$-Lipschitz for the
hyperbolic metric, giving a contradiction.

If $\|g\|\to\infty$ and $g/\|g\|\to A$, then $\|A\|=1$ and $\det A=0$.
The boundary limit of $g\cdot I$ is the image line of $A$ because
$gg^{\mathsf t}/\|g\|^2\to AA^{\mathsf t}$. Applying the same argument
to $g^{-1}$ gives the image of $\operatorname{adj}(A)$, namely the
kernel line of $A$. Both lines belong to the limit set. If $b_0Av_i=0$,
then either the image lies in $\ker b_0$ or the kernel contains $v_i$.
Each possibility contradicts irrationality. By compactness,
\begin{equation}\label{eq:size}
|F_i(g)|\sim |L_i(g)|\sim\|g\|\quad(\|g\|\text{ sufficiently large}).
\end{equation}
In particular all four entries of a large group element are comparable
in absolute value to its norm, by taking coordinate rows and columns.
Thus the four smooth sign cutoffs for $b_0xv_i$ can be chosen to sum
to one at $x=g/T$ throughout a fixed annulus for large $T$. There the
signs agree with those of the shifted forms. The map $g\mapsto b_0g$
is injective on $\Gamma$ because the stabilizer of $b_0$ consists of
unipotents.

\subsection{Smooth cuts on a geodesic}
The scales in our factorizations may depend on a conductor as well as on $T$.
We need uniform bounds even when some of them stay bounded.

\begin{lemma}\label{lem:blocks}
Fix $k\ge2$. For any real scales $L_j\ge1$ with $\prod_j L_j=T$ and any test function $P$ on
$\Gamma$,
\begin{equation}\label{eq:blocks}
\sum_g W(g/T)P(g)
=\sum_{\substack{g_j\in\Gamma\\ \|g_j\|\sim L_j}}
\Psi_T(g_1/L_1,\ldots,g_k/L_k)\,P(g_1\cdots g_k).
\end{equation}
The shell constants depend only on the fixed data.
The functions $\Psi_T$ are supported in a common compact box,
have uniform bounds on every fixed derivative and vanish unless
the normalized product lies in the support of $W$. On the box they
are sums of products of single-block functions of modulus at most
one with uniformly summable coefficients.
\end{lemma}

\begin{proof}
For a positive definite matrix let $\mathcal N$ divide by the
square root of its determinant. For the cut after $j<k$ factors
write $X=L_1\cdots L_j$ and $Y=T/X$. Set
$$
p_j=\mathcal N(X^{-2}I+Y^{-2}gg^{\mathsf t}).
$$
The matrices on the segment from $I$ to $gg^{\mathsf t}$ are diagonal
in the eigenbasis of $gg^{\mathsf t}$, with eigenvalues $e^t,e^{-t}$.
Writing $u\ge1$ for the larger eigenvalue of $gg^{\mathsf t}$ we have
$u\sim T^2$ on the support of $W(g/T)$. The eigenvalue ratio at the cut is
$$
\frac{X^{-2}+Y^{-2}u}{X^{-2}+Y^{-2}/u}
=\frac{1+X^4u/T^2}{1+X^4/(uT^2)}\sim X^4.
$$
It increases with $X$ and lies between $1$ and $u^2$. Hence all the cuts
lie in order on this segment and
$\operatorname{dist}(I,p_j)=2\log X+O(1)$.

For $g\in\Gamma$ these segments lie in a fixed neighborhood of the
orbit by convex cocompactness and convexity of distance to the
hull. Choose a nonnegative smooth compactly supported $\psi$ on
the plane such that $\sum_{h\in\Gamma}\psi(h^{-1}\cdot p)=1$ in
this neighborhood. To construct it take a smooth compactly supported
function at least one on a sufficiently large closed ball about $I$,
and multiply by a smooth function of its locally finite periodization
which agrees with the reciprocal above one and vanishes near zero.
Insert this partition of unity at every cut. The successive choices
of $h$ are the prefixes of the factorization, with endpoints $I,g$.
Adjacent prefix orbit points have distance $2\log L_j+O(1)$,
giving the indicated individual shells.

For a prefix $h$ and suffix $v=h^{-1}g$ the argument of $\psi$ is
$$
\mathcal N\left(\operatorname{adj}(h/X)\operatorname{adj}(h/X)^{\mathsf t}
+(v/Y)(v/Y)^{\mathsf t}\right).
$$
For actual group factors the determinant in this expression equals
$X^{-4}+Y^{-4}+\|g/T\|^2$. Indeed conjugating the sum by $h$ recovers
$X^{-2}I+Y^{-2}gg^{\mathsf t}$ and $XY=T$. This gives a positive lower bound
on the support of $W$. To extend to independent matrix variables, express
$h/X$ and $v/Y$ as products of the normalized factors. Multiply by a smooth
function of the determinant vanishing below half the lower bound and equal to
one above the bound. Extend the resulting factor by zero at singular matrices. Smooth cutoffs in
the box and away
from the zero determinant therefore give the stated derivative
bounds. Expand the resulting weight on a slightly larger periodic
box. Integration by parts in a fixed dimension gives a uniform bound
on the absolute sum of the Fourier coefficients. Keep the individual
shell restrictions when applying this expansion.
\end{proof}

\section{Cancellation with one Fourier hypothesis}\label{sec:two-weights}
\subsection{Short relative matrices}
We first treat the two coordinates of $b_0\gamma$.
A change of group in Section~\ref{sec:green} will handle the
affine forms. Set
\begin{equation}\label{eq:scales}
e_0=1-\delta,\quad \beta=3/50,\quad \nu=17/1000,\quad
R=T^\nu,\quad Y=R^{1/2},\quad X=T/Y .
\end{equation}

\begin{proposition}\label{prop:fourier}
Assume $0<e_0\le1/500$. For fixed $C$ let $f,g$ be sequences of
modulus at most one, supported in $[-CT,CT]$. If
$\|\widehat f\|_\infty\le T^{-\beta+o(1)}$, then
\begin{equation}\label{eq:four}
\left|\sum_{\gamma\in\Gamma}w_A(\gamma)
f((b_0\gamma)_1)g((b_0\gamma)_2)\right|
\ll T^{2\delta-1/10000}.
\end{equation}
Either coordinate may carry the small Fourier weight. The result
allows any fixed congruence condition, including no condition.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:blocks} at scales $X,Y$. Fix the two matrix
classes at the given level and separate the smooth weight, keeping
the individual shells. Cauchy--Schwarz on the first factor and
injectivity of its row map bound the square of each resulting sum by
a constant times $X^{2\delta}\mathcal E$, where
$$
\mathcal E=\sum_{z\in\Z^2}\Phi(z/X)
\left|\sum_{w\in\mathcal W}a_w f((zw)_1)g((zw)_2)\right|^2.
$$
Here $\Phi$ is nonnegative, smooth, compactly supported and at least
one on the required box, $\mathcal W$ is a subset of the group shell
of size parameter $Y$, and $|a_w|\le1$. To exchange coordinates one
can multiply the right factors by a quarter turn and reflect a weight.
This changes relative matrices by a signed permutation conjugacy and
preserves the Fourier supremum.

Expand the square. For two right factors set
$$
H=w^{-1}w'=\begin{pmatrix}a&c\\ b&d\end{pmatrix},
\quad (x,y)=zw,\quad (u,v)=(x,y)H.
$$
Group the pairs by dyadic $S$ with $\|H\|\sim S\ll R$.
Each $H$ has multiplicity $O(R/S)$. Indeed a primitive row of
$w$ of length comparable to $Y$ is sent to length $O(Y)$ by $H$.
Its direction lies in arcs of total length $O(1/S)$ by singular
value decomposition. Distinct directions modulo sign are separated
by $\gg Y^{-2}$ by the integral determinant bound, and there are
only $O(1)$ completions of each such row in the shell.
There are $O(S^2)$ possible $H$, by the same primitive row and
completion count at scale $S$. A pair contributes at most $O(X^2)$,
so $S\le R^{3/4}$ gives a total of $O(X^2 R^{2-1/4})$.

For larger $S$, each of $|a|,|b|,|c|,|d|$ is comparable to $S$
by Section~\ref{sec:geometry}. For a fixed $a$ let $\mathcal H_a$
contain all integral matrices of determinant one with that entry
and these size bounds. Each $b$ allows $O(1)$ choices since
$ad\equiv1\bmod |b|$. Each $d$ allows $T^{o(1)}$ choices by
$bc=ad-1\ne0$. In particular $|\mathcal H_a|\ll S$.

\subsection{Keeping the real cutoff through differencing}
The absolute contribution of one pair, ignoring its coefficients,
is
$$
C_{w,w'}=\left|\sum_{x,y}
\Phi((x,y)w^{-1}/X)f(x)g(y)\overline{f(u)g(v)}\right|.
$$
After Cauchy--Schwarz against $g(y)$, sum the remaining square
over \emph{all} $y\in\Z$. This is finite by the support and $b\ne0$.
Use $x+h,x$ in the expansion. Since both real cutoffs are present,
$|h|\ll X/Y=T/R$ by the length of the first row of $w^{-1}$.
Set
$$
f_h(x)=f(x+h)\overline{f(x)},\quad
U(u)=\overline{f(u+ah)}f(u),\quad V_0(v)=\overline{g(v+ch)}g(v).
$$
For fixed $a,h$ the function $U$ is independent of the remaining
entries of $H$. Fix a small $\varepsilon>0$. Invert the product
$\Phi(z/X)\Phi(z/X+(h,0)w^{-1}/X)$ in the real variable $z/X$.
Its transform has uniform rapid decay. The linear transformation
$z\mapsto(x,u)$ has columns given by the first columns of $w,w'$
and determinant $b$. Its inverse has entries $O(Y/S)$. Truncating
the real transform at $T^\varepsilon$ thus costs an arbitrarily
large inverse power of $T$ and leaves modulations with
$$
|\xi|,|\zeta|\ll T^\varepsilon R/(ST).
$$
Write $B=|b|$, $D=|d|$, $L=BD$. Eliminate $y$ using
$u\equiv ax\bmod B$ and $v=(du-x)/b$. Set
$$
S_{H,h}(\xi,\zeta)=\frac B{T^2}\sum_{x,u:\,u\equiv ax\bmod B}
f_h(x)e(\xi x)U(u)e(\zeta u)V_0((du-x)/b).
$$
The first Cauchy--Schwarz step costs $O(T)$ and each shift
contributes $T^2/B$ times this normalized expression. Averaging $h$
over a common interval $|h|\le C_0T/R$ large enough for all
pairs, we obtain the following estimate with the supremum restricted
to the displayed modulation bounds. The factor in front is
$T(T^2/B)(T/R)X^{-4}=R/B\ll R/S$.
\begin{equation}\label{eq:diff}
(C_{w,w'}/X^2)^2\ll (R/S)\E_h\sup_{\xi,\zeta}|S_{H,h}(\xi,\zeta)|
+O(T^{-90}).
\end{equation}

\subsection{Two projected Fourier measures}
For each $x_0\bmod L$ choose $0\le r<B$ and $0\le s<D$ by
$$
r\equiv ax_0\bmod B,\quad s\equiv-b^{-1}x_0\bmod D,\quad
z_0=\frac{dr-x_0-bs}{bd}.
$$
Since $(b,d)=(a,b)=1$ and $ad-bc=1$, the two residues are independent
and uniform for uniform $x_0$, and $z_0$ is integral. Write
$x=x_0+bd k$, $u=r+bj$, giving $v=s+d(j+z_0-k)$. On the circle set
\begin{align*}
U_r(t)&=\frac B T\sum_j U(r+bj)e(\zeta(r+bj))e(jt),\\
V_s(t)&=\frac D T\sum_j V_0(s+dj)e(jt),\\
F_{x_0}(t)&=\frac L T\sum_k f_h(x_0+bd k)e(kt).
\end{align*}
Extracting the constant coefficient with normalized circle measure gives
\begin{equation}\label{eq:three}
S_{H,h}=\frac T D\int \E_{x_0}
e(z_0 t+\xi x_0)U_r(t)V_s(-t)F_{x_0}(-t+bd\xi)\,dt .
\end{equation}
First use Cauchy--Schwarz on $x_0$, pairing $U_r V_s$ against
the last factor with the phase. The mean square of $U_r V_s$ factors.
Next apply Cauchy--Schwarz in $t$ and use
$\int\E_s |V_s|^2\ll D/T$. The result is
$$
|S_{H,h}|^2\ll\frac TD\int
\E_r|U_r(t)|^2\,\E_{x_0}|F_{x_0}(-t+bd\xi)|^2\,dt .
$$

Define measures of bounded mass by Parseval,
$$
d\mu_{a,h}(\theta)=T|\widehat U(\theta)|^2\,d\theta,\quad
d\nu_h(\phi)=T|\widehat{f_h}(\phi)|^2\,d\phi .
$$
The density of the pushforward of $\mu_{a,h}$ under
$\theta\mapsto b(\theta-\zeta)$ is $(T/B)\E_r|U_r(t)|^2$.
Indeed expand the transform by residue classes and average the square
over the $B$ preimages. Orthogonality removes the cross terms.
The same calculation with signed step $bd$ gives the density
$(T/L)\E_{x_0}|F_{x_0}(t)|^2$ for the pushforward of $\nu_h$
under $\phi\mapsto bd\phi$.

For example, for the first density,
the $B$ points with $b(\theta-\zeta)=t$ give
$$
\frac1B\sum_{\theta:\,b(\theta-\zeta)=t}T|\widehat U(\theta)|^2
=\frac{T}{B^2}\sum_{0\le r<B}|U_r(t)|^2 .
$$
The pushforward of $\nu_h$ has a density that is a trigonometric polynomial of degree $O(T/L)$.
Reproduce it by a kernel with smooth Fourier cutoff equal to one
on this range. By Poisson summation its modulus is bounded by
$C_N(T/L)(1+(T/L)\|t\|_{\R/\Z})^{-N}$ for every fixed $N$.
The factor $T/L$ cancels the $L/T$ in the mean square of $F_{x_0}$,
leaving just $B/D=O(1)$ after both pushforwards. Taking $N$ large
in terms of $\varepsilon$ and absorbing the two modulations gives
\begin{equation}\label{eq:overlap}
\sup_{\xi,\zeta}|S_{H,h}|^2
\ll\iint\mathbf1_{\{\|b(\theta+d\phi)\|_{\R/\Z}
\le C_\varepsilon T^\varepsilon RS/T\}}
\,d\mu_{a,h}(\theta)d\nu_h(\phi)+O(T^{-90}).
\end{equation}
Indeed $L\ll RS$ and $|b\zeta|+|bd\xi|\ll T^\varepsilon RS/T$.
Both measures are now independent of $H$ once $a,h$ are fixed.

\subsection{Counting coincidences}
Fix $a,h,\theta,\phi$, and write $K$ for the number of matrices
in $\mathcal H_a$ satisfying the indicator in \eqref{eq:overlap}.
Among ordered pairs of solutions those with equal $d$ number at
most $KT^{o(1)}$. For two with $d_1\ne d_2$, multiply the two
linear forms by $b_2,b_1$ respectively and subtract. We obtain
$$
0<|\ell|=|b_1 b_2(d_1-d_2)|\ll S^3,\quad
\|\ell\phi\|_{\R/\Z}\ll_\varepsilon T^\varepsilon RS^2/T .
$$
For a given nonzero $\ell$ there are $T^{o(1)}$ factorizations,
and each $b_i$ permits $O(1)$ choices of $d_i$. Hence
$$
K\le T^{o(1)}(1+\sqrt{N(\phi)}),\quad
N(\phi)=\sum_{1\le \ell\le C_1 S^3}
\mathbf1_{\{\|\ell\phi\|_{\R/\Z}\le C_2 T^\varepsilon RS^2/T\}} .
$$
The constants allow for all the size bounds above.
Indeed the two counts of ordered pairs give
$K^2\le T^{o(1)}(K+N(\phi))$.
For fixed $\phi$ Parseval in the shift gives
$$
\sum_{h\in\Z}|\widehat{f_h}(\phi)|^2
= T^2\int|\widehat f(t)|^2|\widehat f(t+\phi)|^2\,dt
\ll T\|\widehat f\|_\infty^2.
$$
To see the identity, take the Fourier series of $\widehat{f_h}(\phi)$ in $h$.
It equals $T\widehat f(t)\overline{\widehat f(t-\phi)}$.
Multiplication by any nonzero integer preserves probability measure on
the circle, so
$$
\int N(\phi)\,d\phi\ll T^\varepsilon RS^5/T .
$$
The average over shifts has denominator comparable to $T/R$.
Using the definition of $\nu_h$ we get
$$
\E_h\int N(\phi)\,d\nu_h(\phi)
\ll \frac{R}{T}T^2\|\widehat f\|_\infty^2\int N(\phi)\,d\phi
\ll T^{\varepsilon+o(1)}R^2S^5 T^{-2\beta}.
$$
In \eqref{eq:overlap} sum over $H$, bound the mass of $\mu_{a,h}$
and apply Cauchy--Schwarz in $\nu_h$ and $h$. Since $\varepsilon$
is arbitrary this gives
\begin{equation}\label{eq:slopes}
\E_h\frac1S\sum_{H\in\mathcal H_a}\sup|S_{H,h}|^2
\le T^{o(1)}(S^{-1}+R S^{3/2}T^{-\beta}).
\end{equation}

By \eqref{eq:diff}, \eqref{eq:slopes}, the $O(S)$ choices of $a$
and the multiplicity $O(R/S)$, two applications of Cauchy--Schwarz give
$$
\frac{\sum_{w,w':\,\|w^{-1}w'\|\sim S} C_{w,w'}}{X^2R^2}
\ll T^{o(1)}(S/R)^{1/2}
(S^{-1}+RS^{3/2}T^{-\beta})^{1/4}
\ll T^{o(1)}R^{-1/4}.
$$
Indeed, $7\nu/2=0.0595<\beta$, so the expression in parentheses
is $O(S^{-1})$ and $(S/R)^{1/2} S^{-1/4}\ll R^{-1/4}$.
Summing the dyadic ranges yields
$\mathcal E\le X^2R^{2-1/4}T^{o(1)}$. Therefore
$$
\frac{X^{2\delta}\mathcal E}{T^{4\delta}}
\le T^{2e_0+o(1)} R^{e_0-1/4},\quad
\frac{\nu}{2}(1/4-e_0)-e_0\ge0.000108>1/10000 .
$$
Taking square roots proves Proposition~\ref{prop:fourier}.
\end{proof}

The same proof covers the smaller Fourier saving in \cite{W1}.
For $0<1-\delta\le4\cdot10^{-7}$ take $\beta=1/1550$ and
$\nu=1/11000$. Then $7\nu/2<\beta$, and the final saving before
the $o(1)$ loss is
$\nu(1/4-e_0)/2-e_0>10^{-5}$. This implies the earlier bound
with saving $2\cdot10^{-8}$.

\section{A smooth model for primes}\label{sec:green}
\subsection{Frequency and height cutoffs}
We adapt the explicit model of Green \cite{Green}.
Use distinct parameters
$$
P=T^{0.12},\quad J=T^{0.121},\quad M=T^{0.19},\quad
\sigma_0=0.19 .
$$
Let $\mathcal Z$ consist of zeros $\rho$ of primitive Dirichlet
$L$-functions with conductor $q=q_\rho\le P$, real part at least
$1-\sigma_0$ and height $|\operatorname{Im}\rho|\le J$. Retain
multiplicities and the character $\chi_\rho$ of each zero.
Adjoin the pole $1$ with the trivial character of conductor one.
Set $\epsilon_1=1$, $\epsilon_\rho=-1$ otherwise, and let
$c_j(n)=\sum_{a\bmod j}^*e(an/j)$. Define
\begin{equation}\label{eq:model}
\Lambda^\circ(n)=\sum_{\rho\in\mathcal Z}
\epsilon_\rho n^{\rho-1}\frac{q_\rho}{\varphi(q_\rho)}
\overline{\chi_\rho(n)}
\sum_{\substack{j\le P/q_\rho\\(j,q_\rho)=1}}
\frac{\mu(j)c_j(n)}{\varphi(j)}
\quad(n\ge1).
\end{equation}
In particular the total frequency denominator is at most $P$.

In Green's Ramanujan expansion the auxiliary index can run to the
full cutoff even after the conductor has been extracted. Here the
restriction $q_\rho j\le P$ bounds the actual denominator. The
height $J$ is slightly larger than $P$, and we apply the explicit
formula first at the larger height $M$. We prove the Fourier
estimate for this choice below.

\begin{lemma}\label{lem:zeros}
For each fixed positive integer $l$ we have
\begin{equation}\label{eq:zeros}
\sum_{\rho\in\mathcal Z} T^{\operatorname{Re}\rho-1}\ll1,\quad
\sum_{\substack{\rho\in\mathcal Z,\ \rho\ne1\\q_\rho\mid l}}
T^{\operatorname{Re}\rho-1}=o_l(1).
\end{equation}
\end{lemma}

\begin{proof}
Green's log-free zero-density bound \cite{Green} counts, with multiplicity,
the zeros of primitive characters of conductor at most $J$ and height
at most $J$ with $\operatorname{Re}\rho>\alpha$ by $O(J^{8(1-\alpha)})$
for $\alpha>4/5$. It applies here since $P<J$. On every occupied range
$j\le(1-\operatorname{Re}\rho)\log T<j+1$ take
$\alpha=1-(j+1)/\log T$, which exceeds $4/5$ for large $T$
since $j\le0.19\log T$. Including the pole, the first sum is
$$
\ll 1+\sum_{j\ge0}\exp(-j+0.968(j+1))\ll1 .
$$
For the second sum there are only finitely many characters.
For $10\le|\Im\rho|\le J$ the Vinogradov--Korobov zero-free region for
Dirichlet $L$-functions and for the zeta function \cite{Khale} gives
$$
(1-\Re\rho)\log T
\gg_l\frac{\log T}{1+(\log J)^{2/3}(\log\log J)^{1/3}}
\gg_l(\log T)^{1/3}(\log\log T)^{-1/3}.
$$
At bounded height the finitely many zeros in the indicated strip have
real parts strictly below one by classical nonvanishing on that line.
The least possible $j$ therefore tends to infinity. The same geometric
majorant proves the second estimate. It is essential here that $l$ be fixed.
\end{proof}

For $n\sim T$ we have $|\Lambda^\circ(n)|\le T^{o(1)}$ by
\eqref{eq:zeros}, the bound $|c_j(n)|\le(j,n)$ for square-free $j$
and $\sum_{j\le P}(j,n)/j\le\tau(n)(1+\log P)$, where $\tau$
is the divisor function.

\subsection{A uniform Fourier error}
\begin{proposition}\label{prop:model}
For fixed $\psi\in C_c^\infty((0,\infty))$ one has
\begin{equation}\label{eq:approx}
\sup_\theta\left|\frac1T\sum_{n\ge1}
\psi(n/T)(\Lambda'(n)-\Lambda^\circ(n))e(n\theta)\right|
\le T^{-0.06+o(1)} .
\end{equation}
\end{proposition}

\begin{proof}
For a primitive $\chi$ of conductor $q$ define
$$
C_\chi(a,d)=\frac1{\varphi(d)}
\sum_{z\bmod d}^{*}\overline{\chi(z)}e(-az/d),\quad q\mid d.
$$
For $(a,d)=1$ this vanishes unless $d=qj$ with $(q,j)=1$ and
$j$ square-free, and $|C_\chi(a,d)|\le\sqrt q/\varphi(d)$,
by the induced Gauss sum formula used in \cite{Green}.
Indeed a primitive character modulo $q$ has Fourier transform supported
on units, with modulus $\sqrt q$ there. Inserting
$\sum_{s\mid(z,d/q)}\mu(s)$ on residues with $(z,q)=1$ gives zero
unless $s=d/q$ by summing the lifts of $z/s$ modulo $q$. The remaining
term requires $(s,q)=1$ and has absolute value at most $\sqrt q$
before division by $\varphi(d)$.
For that modulus, summing
$C_\chi(a,d)e(an/d)$ over reduced $a$ gives
$$
\frac q{\varphi(q)}\overline{\chi(n)}
\frac{\mu(j)c_j(n)}{\varphi(j)}.
$$
This follows by the Chinese remainder theorem, ordinary Fourier
inversion on the primitive character at $q$, and the Ramanujan sum
at $j$. Thus the periodic factor for each $\rho$ in \eqref{eq:model}
has exactly this expansion with $d\le P$.

For each $\theta$ at most one reduced fraction $a/d$ modulo one
with $d\le P$ satisfies $\|\theta+a/d\|_{\R/\Z}\le T^{-0.7}$.
The remaining terms in the model give a negligible contribution.
In fact $N$ differences on the smooth weight give a bound
$$
\ll_N T^{\operatorname{Re}\rho-1}
\left(\frac{1+J}{T\|\theta+a/d\|_{\R/\Z}}\right)^N
$$
for each normalized sum before the coefficient. This absorbs
the $O(P^2)$ possible frequencies by choosing $N$ large.
For the single close fraction set $\eta=\theta+a/d\bmod1$ in
$[-1/2,1/2]$. Poisson summation replaces the normalized model sum
for this frequency and zero by
$$
I_\rho(\eta)=T^{-1}\int_0^\infty
\psi(x/T)x^{\rho-1}e(\eta x)\,dx
$$
up to any inverse power of $T$, by repeated integration by parts
on the nonzero dual frequencies.

Call $\theta$ major if some reduced $a/d$ with $d\le P$ has
$|\eta|\le2P/(dT)$. Otherwise a reduced Dirichlet approximation
with error at most $1/(d\lfloor T/P\rfloor)$ and denominator $d$ at most $\lfloor T/P\rfloor$ has denominator greater
than $P$. For this approximation the classical exponential sum estimate in \cite{Green} is
$$
\left|\sum_{n\le x}\Lambda(n)e(n\theta)\right|
\ll (xd^{-1/2}+x^{4/5}+\sqrt{xd})(\log(2x))^4,
$$
where $\Lambda$ is the von Mangoldt function. The approximation
error is at most $d^{-2}$. For $x\sim T$ both $d^{-1/2}$ and
$(d/x)^{1/2}$ are $O(P^{-1/2})$. Partial
summation then gives $T^{o(1)}P^{-1/2}$ for the normalized prime sum,
since removing prime powers costs $T^{-1/2+o(1)}$.

If there is a close fraction in this minor case, return to the
notation $a/d$ for that fraction, with $d\le P$. Then
$T|\eta|>2P/d$. The integral $I_\rho(\eta)$ is bounded by
$O(T^{\operatorname{Re}\rho-1}(T|\eta|)^{-1/2})$.
Indeed rescale to a fixed compact interval and use the first
derivative bound when $|\operatorname{Im}\rho|$ is below a small
multiple of $T|\eta|$, and the second derivative bound otherwise.
Multiplying by $|C_\chi(a,d)|\le T^{o(1)}d^{-1/2}$ and using
\eqref{eq:zeros} proves the estimate on the minor arcs.

On the major arcs the close fraction is the major one. For the
prime sum expand $e(-an/d)$ on the units modulo $d$ by
character orthogonality. More explicitly, for $(n,d)=1$ one has
$$
e(-an/d)=\sum_{\chi\ {\rm primitive},\ \operatorname{cond}\chi\mid d}
C_\chi(a,d)\chi(n).
$$
The nonunit prime powers cost $T^{-1+o(1)}$ in the normalized
von Mangoldt sum. Passing from $\Lambda$ back to $\Lambda'$ costs
$T^{-1/2+o(1)}$ here as well. For each character use the explicit formula
in the form used in \cite{Green}. If $\chi_d$ is the character modulo $d$
induced by $\chi$, then for $d\le M\le x$,
$$
\sum_{n\le x}\Lambda(n)\chi_d(n)
=\sum_{\rho}^{*}\epsilon_\rho\frac{x^\rho}{\rho}
+O((x^{1-\sigma_0}+x/M)T^{o(1)})\quad(x\sim T).
$$
The star restricts the sum to the zeros of $L(s,\chi)$ with
$\operatorname{Re}\rho\ge1-\sigma_0$, $|\operatorname{Im}\rho|\le M$,
including the pole for the trivial primitive character.
The formula allows $0<\sigma_0\le1/2$. The inequalities $d\le M\le x$ hold on the range
$x\sim T$. Partial summation costs $O(1+T|\eta|)$, and the
sum of absolute character coefficients is at most $\sqrt d$ by
orthogonality. The normalized error is therefore at most
$$
T^{-0.19+o(1)}\sqrt d\,(1+2P/d)\ll T^{-0.07+o(1)} .
$$
The main terms are the integrals $I_\rho(\eta)$ with the indicated
coefficients and signs. At heights between $J$ and $M$ these
integrals are negligible to arbitrary power, since
$J/P=T^{0.001}$ and $T|\eta|\le2P$. Integrate repeatedly against
the logarithmic phase. After rescaling, each integration costs
$O((1+T|\eta|)/|\operatorname{Im}\rho|)=O(T^{-0.001})$.
This absorbs the polynomial number of terms, which also follows
from the density bound at height $M$. The remaining terms agree
with \eqref{eq:model}.
\end{proof}

\subsection{Changing the linear forms}
To use Proposition~\ref{prop:fourier} in a good class, fix a
representative $g_A$ and write $g=g_A h$ for
$h\in\Gamma(m)=\ker(\Gamma\to\Gamma_m)$. The conjugate
$V^{-1}\Gamma(m)V$ lies in $\SL_2(\Z)$ since $\Delta\mid m$.
It has the same critical exponent and the same geometric hypotheses.
The sign of $\det V$ causes no problem, as conjugation by a
negative determinant matrix corresponds to an orientation reversing
isometry. Write $b_0g_AV=k b_1$ with $k\ge1$ and $b_1$ primitive.
The new row $b_1 V^{-1}hV$ has coordinates $x_i$ with
$F_i(g)=kx_i+u_i$.
The new real weight $W(g_AV(\,\cdot\,)V^{-1})$ is still smooth on a
fixed compact shell.

Restricting to a fixed residue class and reindexing by an affine
progression preserves the normalized Fourier bound up to a fixed
factor, by expanding the residue indicator in characters.
For instance, if $f$ is supported at the required scale, then
$$
\frac1T\sum_{x\in\Z}f(kx+u)e(x\theta)
=\frac1k\sum_{j\bmod k} e(-u(\theta+j)/k)\widehat f((\theta+j)/k).
$$
Reflections also preserve the bound. Choose $\psi$ equal to one on the required
normalized positive coordinate interval. On each sign piece apply
Proposition~\ref{prop:fourier} twice using \eqref{eq:approx}, scaling
down the weights by $T^{o(1)}$ as necessary. Returning to the
original group, we get
\begin{align}
\sum_g w_A(g)\Lambda'(|F_1(g)|)\Lambda'(|F_2(g)|)
&=\sum_g w_A(g)\Lambda^\circ(|F_1(g)|)\Lambda^\circ(|F_2(g)|)
\nonumber\\
&\quad+O(T^{2\delta-1/10000+o(1)}).
\label{eq:replace}
\end{align}

\section{Decay with the conductor}\label{sec:conductor}

For an irreducible unitary representation of $G_l$, its conductor
is the least divisor $r$ of $l$ through which it factors. This is
obtained by taking the least level at each prime in the Chinese
remainder decomposition. We regard the representation as a
representation $\pi$ of $G_r$ and write $\pi(g)$ for its value at
$g\bmod r$. All representation norms below are operator norms.
We use the full groups $G_r$ even when $\Gamma_r$ is a proper
subgroup.

\subsection{A bound for arbitrary coefficients}

\begin{lemma}\label{lem:conductorblock}
Let $\pi$ have conductor $r$. For each fixed $C\ge1$, all
$Z\ge1$ and all complex coefficients $|a_\gamma|\le1$,
\begin{equation}\label{eq:conductorblock}
\left\|Z^{-2\delta}\sum_{\gamma\in B_{CZ}}
a_\gamma\pi(\gamma)\right\|_{\mathrm{op}}
\ll_{C,\varepsilon} r^{1+\varepsilon}\min(Z,r^{3/2})^{1-2\delta}
\quad(\varepsilon>0).
\end{equation}
\end{lemma}

\begin{proof}
The ball count gives the assertion for $r=1$. For $r>1$ we first
verify that
\begin{equation}\label{eq:conductordim}
\dim\pi\ge\frac{\varphi(r)}{4^{\omega(r)}}\gg_\varepsilon
r^{1-\varepsilon},
\end{equation}
where $\omega(r)$ counts distinct prime divisors. At each $p^j$
exactly dividing $r$, the corresponding tensor factor restricts
to the upper unipotent subgroup with at least one character of
order $p^j$. Otherwise $I+p^{j-1}E_{12}$ would act trivially,
where $E_{ab}$ denotes a matrix unit. For $j=1$ the conjugates
generate the group by elementary row operations. For $j\ge2$
the kernel of reduction to level $p^{j-1}$ consists of
$I+p^{j-1}X$ with $X$ traceless modulo $p$, with addition as the
law on $X$. The conjugates of $E_{12}$ span this space, since
they include $-E_{21}$ and
$E_{12}-E_{21}-E_{11}+E_{22}$, also in characteristic two.
In both cases the conductor would drop. Conjugating a character
of order $p^j$ by diagonal matrices gives its multiples by all
unit squares. There are at least $\varphi(p^j)/4$ such squares,
since $x^2=1\bmod p^j$ has at most four solutions. Multiplication
over the primes proves \eqref{eq:conductordim}.

Take $L=\min(Z,r^{3/2})$. We bound the number of congruent pairs by
\begin{equation}\label{eq:conductorpairs}
\#\{(u,v)\in B_{CL}^2:u\equiv v\bmod r\}
\ll_{C,\varepsilon} L^2 r^\varepsilon .
\end{equation}
Fix $D=u^{-1}v$. On a dyadic range $\|u\|\sim U$, choose a
row $x$ of $u$ of length comparable to $U$. It is primitive, and
the remaining row has $O(1)$ possibilities since two completions
differ by an integer multiple of $x$. The inequality $\|xD\|\le CL$
restricts the direction of $x$ to arcs of total length
$O_C(\min(1,L/(U\|D\|)))$, by projecting onto the left singular
direction for the larger singular value of $D$. Distinct primitive
directions modulo sign have separation $\gg U^{-2}$ by the integer
determinant bound. Thus at this scale the count is
$$
\ll_C 1+\min(U^2,LU/\|D\|)\ll_C LU/\|D\|
$$
whenever the range is nonempty, since
$\|D\|\le\|u^{-1}\|\|v\|\ll_C UL$. Summing over $U$ gives
$O_C(L^2/\|D\|)$ possibilities for each $D$.

Now $D=I+rE$ with $E$ integral, so $\Tr D=2-r^2\det E$.
An element of trace $2$ must be $I$, and one of trace $-2$
must be $-I$ by squaring and using the exclusion of nonidentity
unipotents. For the remaining elements on $\|D\|\sim M$ we have
$M\gg r^2$. There are $O(M/r^2)$ choices for the trace and
$O(M/r)$ for the first diagonal entry. These determine the
product of the off-diagonal entries, which is nonzero since an
integral triangular matrix of determinant one has trace $\pm2$.
As $M\ll_C L^2$, the divisor bound gives $O_{C,\varepsilon}(r^\varepsilon)$
choices for the two entries. Summing over dyadic $M$ yields
$$
\sum_{\substack{D\in B_{C^2L^2}\\D\equiv I\bmod r}}
\frac1{\|D\|}
\ll_{C,\varepsilon}1+r^\varepsilon L^2/r^3\ll_{C,\varepsilon}r^\varepsilon .
$$
This proves \eqref{eq:conductorpairs}.

Group the coefficients by their residue $x\in G_r$, with sum $A_x$
in each class. By finite group Plancherel and the bound of the
operator norm by the Hilbert--Schmidt norm,
$$
\left\|\sum_x A_x\pi(x)\right\|_{\mathrm{op}}^2
\le \frac{|G_r|}{\dim\pi}\sum_x |A_x|^2
\ll_{C,\varepsilon}r^{2+2\varepsilon}L^2 .
$$
Here $|G_r|=r^3\prod_{p\mid r}(1-p^{-2})\le r^3$ and the sum
of squares is bounded by \eqref{eq:conductorpairs}. Dividing the
norm by $L^{2\delta}$ gives \eqref{eq:conductorblock} at $Z=L$.

For $Z>L$, choose one factorization $\gamma=\gamma_1\gamma_2$
per element, with $\|\gamma_1\|\ll_C L$ and
$\|\gamma_2\|\ll_C Z/L$. Indeed, choose $\gamma_1\cdot I$
within bounded distance of the point at distance $2\log L$
on the geodesic from $I$ to $\gamma\cdot I$, using convex
cocompactness as in Lemma~\ref{lem:blocks}. For a shorter segment
take $\gamma_1=\gamma$. For each fixed $\gamma_2$ the first
factors are distinct. Apply the bound at $L$ to their sum, with
zero coefficients elsewhere, and use unitarity of $\pi(\gamma_2)$.
The $O_C((Z/L)^{2\delta})$ possibilities for $\gamma_2$ account
for the change in normalization.
\end{proof}

\subsection{The congruence closure}\label{sec:closure}
Here is the promised justification for the choice of $m$.
Lemma~\ref{lem:conductorblock} used only the geometry, total ball
count and representations of the full finite groups. In particular
its proof required no information on the images $\Gamma_l$.

Let $\pi$ be an irreducible representation of $G_l$ with a unit
vector fixed by $\Gamma_l$, and let its conductor be $r$. Taking
all coefficients equal to one in \eqref{eq:conductorblock} gives
$$
Z^{-2\delta}|B_Z|\le
\left\|Z^{-2\delta}\sum_{\gamma\in B_Z}\pi(\gamma)\right\|_{\mathrm{op}}
\ll r^{-1/2+3(1-\delta)+1/10}\quad(Z\ge r^{3/2}).
$$
Let $Z$ tend to infinity. Since $c_\Gamma>0$, all such conductors
are bounded independently of $l$. Choose $m$ divisible by $6\Delta$ and
by all integers up to this bound. By Frobenius reciprocity every
irreducible constituent of $\C[G_l/\Gamma_l]$ has a $\Gamma_l$-fixed
vector. Every constituent therefore factors through $G_{(l,m)}$.
The corresponding kernel fixes the identity coset, so
$$
\ker(G_l\longrightarrow G_{(l,m)})\subseteq\Gamma_l .
$$
This holds for every $l$. In particular every element of the
principal kernel at level $m$ reduces into $\Gamma_l$ at every
level, which proves the assertion about the closure.

\subsection{A row estimate with complex powers}
Use probability norms on finite groups. Let $K_r$ be the subgroup
of $G_r$ fixing $b_0$ on the right and congruent to the identity
modulo $(r,m)$. In particular $[G_r:K_r]\ll_m r^2$.
Say a function on $G_r$ has exact conductor $r$ if it lies in the
sum of the isotypic spaces of conductor $r$ in the regular representation.

\begin{proposition}\label{prop:row}
Let $h$ have exact conductor $r$ and be left invariant by $K_r$.
Suppose $r\le mP^2$ and $\rho,\rho'\in\mathcal Z$.
On a sign piece where $|L_i(g)|\sim T$,
\begin{equation}\label{eq:row}
\left|T^{-2\delta}\sum_{g\in\Gamma} W(g/T)
\left(\frac{|F_1(g)|}{T}\right)^{\rho-1}
\left(\frac{|F_2(g)|}{T}\right)^{\rho'-1}h(g\bmod r)\right|
\ll r^{-3/5}\|h\|_2 .
\end{equation}
\end{proposition}

\begin{proof}
The estimate $\|h\|_\infty\ll_m r\|h\|_2$ follows from the index
bound and covers bounded $r$. In the complex powers alone, replacing
$F_i$ by $L_i$ costs $O_m(rJ/T)\|h\|_2$, by the derivative bound
on the sign piece. This is acceptable since
$r^{8/5}J/T\ll_m T^{-0.495}$.
Apply Lemma~\ref{lem:blocks} with the five scales
\begin{equation}\label{eq:five}
r,\quad Z,\quad r^{3/2},\quad Z,\quad r^{9/8},
\quad Z=(T/r^{29/8})^{1/2}\gg_m T^{0.065}.
\end{equation}
We first give the estimate for separated bounded weights. Each
block sum at scale $L$ is normalized by $L^{-2\delta}$.

The first block pushes forward to $K_r\backslash G_r$ with a
density of $L^2$ norm $O_m(r^{1-\delta})$ relative to uniform
measure. Its total variation is bounded. In each coset the primitive
row is fixed modulo $r$ and lies in a box of side $O(r)$. It has
only boundedly many lifts in the box, each occurring at most once.
The absolute mass per coset is thus $O(r^{-2\delta})$. Multiplying
by the index and taking square roots gives the estimate.

The third and fifth sums act by right translation on this quotient,
which preserves the exact conductor spaces. Lemma~\ref{lem:conductorblock}
bounds the corresponding operators there by
$$
O_\varepsilon(r^{-1/2+3e_0+\varepsilon})
\quad\text{and}\quad
O_\varepsilon(r^{-1/8+(9/4)e_0+\varepsilon})
$$
respectively. Keep the two even factors fixed. Their translations
are isometries. Pair the resulting function with the first density
and sum absolutely over the two even factors. The ball count then
bounds the normalized expression for separated weights by
$$
O_\varepsilon(r^{-5/8+(25/4)e_0+2\varepsilon})\|h\|_2.
$$
Taking $\varepsilon=1/400$ gives at most the exponent $-0.6075$.

It remains to separate the complex powers uniformly for fixed even
blocks. Write $A_j$ for the normalized matrices in \eqref{eq:five}.
Replace $A_2,A_4$ by their leading rank one terms. The errors are
$O(Z^{-2})$ since their determinants equal $Z^{-2}$ and their
norms are bounded above and below. In either normalized linear
form denote the resulting scalar by $x_0$ and the discarded part
by $y$. If the leading terms are $a_2 b_2^{\mathsf t}$ and
$a_4 b_4^{\mathsf t}$ with all vectors bounded, then
$$
x_0=(b_0 A_1a_2)(b_2^{\mathsf t}A_3a_4)
(b_4^{\mathsf t} A_5 v_i).
$$
Here $b_0$ is the original row. The error $y$ is a sum of a bounded
number of products of individual odd-block functions with product
of supremum norms $O(Z^{-2})$, by expanding in matrix entries.
On the support of the smooth weight, $|x_0|$ and each scalar factor
in it are bounded away from zero. For $\rho$ or $\rho'$ use
$$
|x_0+y|^{\rho-1}
=|x_0|^{\rho-1}
\sum_{j=0}^{79}\binom{\rho-1}{j}(y/x_0)^j+O((J Z^{-2})^{80}).
$$
This is Taylor expansion in the real variable $y/x_0$ with
$1+y/x_0>0$. Each preceding term separates in the odd factors
with total cost $O(1)$, since $JZ^{-2}\ll_m T^{-0.009}$.
One may truncate the individual denominators away from zero
off the support before expanding the smooth weight in its absolutely
summable series. The error for both powers together costs at most
$O_m(r T^{-0.72})\|h\|_2$, absorbed since $r\le m T^{0.24}$.
More precisely,
$r^{8/5} T^{-0.72}\ll_m T^{-0.336}$. We keep all five finite group
matrices unchanged and in their original order.
This proves \eqref{eq:row}.
\end{proof}

\subsection{A stronger estimate at smaller conductors}
We record the small-conductor estimate of \cite{W1} for comparison.
It gives an operator bound for an individual representation. The estimate
\eqref{eq:row} reaches the larger levels $mP^2$ required by \eqref{eq:model}.

\begin{corollary}\label{prop:conductor}
Assume \eqref{eq:delta}, set $Q=T^{1/250}$, and let
$r\le mQ^4 T^{10^{-8}}$. Let $\pi$ be irreducible of conductor $r$
and $1-1/48\le\operatorname{Re}\rho,\operatorname{Re}\rho'\le1$,
$|\operatorname{Im}\rho|,|\operatorname{Im}\rho'|\le Q$.
On a sign piece for $(c,d)=b_0g$ we have
\begin{equation}\label{eq:conductordecay}
\left\|T^{-2\delta}\sum_{g\in\Gamma}W(g/T)
\left(\frac{|c|}{T}\right)^{\rho-1}
\left(\frac{|d|}{T}\right)^{\rho'-1}\pi(g)\right\|_{\rm op}
\ll r^{-5}.
\end{equation}
\end{corollary}

\begin{proof}
Use twenty-three factors of common scale $Z=T^{1/23}$.
Fix the eleven even factors and retain only their leading rank one
terms in the two real coordinates. Each normalized coordinate changes
by $O(Z^{-2})$, so the product of powers changes by $O(QZ^{-2})$.
The normalized contribution of the error has that same bound by
unitarity and the ball count in each factor. Each leading coordinate
is a product of twelve scalars, one per odd factor. The first and
last scalars contain the initial row and a coordinate column, respectively.
As in Proposition~\ref{prop:row}, truncate their absolute values away
from zero off the support, then separate the smooth weight. Keeping the
representation matrices in their original order, the twelve odd sums
now contribute twelve copies of \eqref{eq:conductorblock}, interleaved
with fixed unitary matrices. The even sums are bounded absolutely.

With $\alpha=4/250+10^{-8}$ we have $3\alpha/2<1/23$ and
$5\alpha<2/23-1/250$. Thus $r^{3/2}\le Z$ for large $T$ and
$QZ^{-2}\ll_m r^{-5}$. The total is
$\ll_\varepsilon r^{-6+36e_0+12\varepsilon}+QZ^{-2}\ll_m r^{-5}$
by taking $\varepsilon=1/100$.
\end{proof}

\section{Local averages and the count in balls}\label{sec:mainterm}
\subsection{Exact conductor projections}
Fix $\rho,\rho'\in\mathcal Z$ with characters $\chi,\chi'$ and
conductors $q,q'$. Use square-free $j,k$ with $qj,q'k\le P$ and
$(j,q)=(k,q')=1$. Set $l=[m,qj,q'k]$, the least common multiple.
Let $\epsilon,\epsilon'$ be the two signs of $F_1,F_2$ on the
chosen piece. On $G_l$ define
$$
H_{jk}(B)=\mathbf1_{B\equiv A\bmod m}
\overline{\chi(\epsilon F_1(B))\chi'(\epsilon'F_2(B))}
\frac{\mu(j)c_j(F_1(B))}{\varphi(j)}
\frac{\mu(k)c_k(F_2(B))}{\varphi(k)} .
$$
The Ramanujan sums are even. Let $h_{jk,r}$ be the orthogonal
projection onto exact conductor $r$ viewed as a function on $G_r$,
taken as zero unless $r\mid l$. Equivalently, first average
conditionally on the residue modulo $r$ and then project onto the
exact constituent levels. The projections commute with left and
right translations. The image of $K_l$ in $G_r$ is $K_r$, since
in an integral basis making $b_0$ the last coordinate row the
stabilizer is upper unipotent and lifting its parameter is a
Chinese remainder problem. Thus $h_{jk,r}$ is left $K_r$-invariant.

\begin{lemma}\label{lem:coeff}
Set $D_0=[m,q,q']$, $l_0=[m,r]$, and
$$
r_1=\prod_{\substack{p\mid r\\p\nmid D_0}}p,\quad
J_0=\prod_{\substack{p\mid D_0\\p\nmid l_0}}p.
$$
A nonzero contribution requires
\begin{equation}\label{eq:div}
r/r_1\mid D_0/J_0,\quad
D_0/J_0\mid \Delta m(r/r_1).
\end{equation}
For every $\varepsilon>0$,
\begin{equation}\label{eq:coeff}
\frac{qq'}{\varphi(q)\varphi(q')}\sum_{j,k}\|h_{jk,r}\|_2
\ll_{\varepsilon,m,V}r^\varepsilon r_1^{-1/2}J_0^{-2+\varepsilon},
\end{equation}
where the sum has the restrictions above.
\end{lemma}

\begin{proof}
First take conditional expectation modulo $l_0$, then modulo $r$
and finally project. The last two operations are contractions.
For $p^a\Vert l_0$, the two entries of $b_0B$ lift independently
and uniformly beyond this level. Indeed make this row the bottom
row by a fixed integral change of basis. At each higher lift
one of its entries is a unit, so the determinant equation solves
for one top entry with the other free among all lifts.
After applying $V$ the module of increments contains
$p^{a+v_p(\Delta)}\Z_p^2$, by the adjugate formula. Conditioning further on the cosets of this
smaller lattice
leaves independent uniform increments in the two coordinates. On a unit
class the mean of a character nontrivial on $1+p^{a+v_p(\Delta)}\Z_p$
vanishes by character orthogonality, and on nonunits its value is zero.
Hence a local
character of conductor exponent greater than $a+v_p(\Delta)$
averages to zero. The Ramanujan factors only see level one.

For $p\nmid l_0$, the matrix $V$ is invertible at $p$.
The row $b_0 B V$ is uniform subject to being nonzero modulo $p$, with independent higher lifts.
Thus any
character of conductor exponent greater than one again gives zero.
At the first level, before exclusion of the origin, each nonempty
local term has mean zero. The two coordinates are independent there,
translations preserve uniformity, and in each coordinate we use at
most one of a nontrivial character and a normalized Ramanujan factor.
Removing the origin leaves an absolute mean at most $1/(p^2-1)$.
In particular a prime of $J_0$ need not give zero after translation.
These restrictions and $r\mid l$ imply \eqref{eq:div}. Indeed the
powers of primes of $D_0$ in $r$ cannot exceed their exponents in
$D_0$, since $l=[m,qj,q'k]$, $j,k$ are square-free and
$(q,j)=(q',k)=1$.

For $p\mid r_1$, its exponent in $r$ is one and $p$ divides
$j$ or $k$. The corresponding normalized Ramanujan factor has
second moment $O(1/p)$ on primitive rows, since the probability
of a specified coordinate value is $O(1/p)$ and the factor has
modulus $1/(p-1)$ away from zero. Other local factors are bounded
by one in modulus. Independence across primes gives a product
of these $L^2$ bounds. There are at most four choices per prime of
$l_0J_0$. Each prime in $J_0$ supplies a factor $1/(p^2-1)$,
and the remaining external primes together cost at most
$\prod_p(1+3/(p^2-1))$. The totient ratios and the bounded costs
per prime of $l_0 J_0$ are absorbed in $(rJ_0)^\varepsilon$
by \eqref{eq:div}. This proves \eqref{eq:coeff}.
\end{proof}

\subsection{Large and small conductors}
Expand the modeled sum in \eqref{eq:replace} and divide by $T^{2\delta}$.
Each pair of zeros or poles carries the factor
$$
\epsilon_\rho\epsilon_{\rho'}\, T^{\rho+\rho'-2}
\frac{qq'}{\varphi(q)\varphi(q')}.
$$
For each $j,k$ sum \eqref{eq:row} over the exact conductor components
of $H_{jk}$. We have $r\le l\le mP^2$.
By Proposition~\ref{prop:row} and Lemma~\ref{lem:coeff}, for fixed
$\rho,\rho'$ the part $r>R_0$ after removing just the factor
$T^{\rho+\rho'-2}$ is at most
\begin{equation}\label{eq:tail}
\ll\sum_{r>R_0}^{\prime} r^{-3/5+\varepsilon}
r_1^{-1/2}J_0^{-2+\varepsilon}\ll_m R_0^{-1/20}.
\end{equation}
Here the prime denotes \eqref{eq:div}, and in the last bound constants
may also depend on $V$ and the shell. Indeed, given $J_0$, the
quotient of $D_0/J_0$ by $r/r_1$ divides $\Delta m$, so there are
boundedly many choices for $r/r_1$. Extract $R_0^{-1/20}$ and
extend the remaining sums over $r_1,J_0$ to all positive integers.
For $\varepsilon=1/100$ the exponents are $-1.04$ and $-1.99$.
The estimate is uniform in the pair and \eqref{eq:zeros} permits
summation against the removed weights.

For bounded $r$, the tail in $J_0$ is likewise uniformly negligible.
With both bounded, the possible $q,q'$ belong to a fixed finite
set by \eqref{eq:div}. Thus all terms involving at least one zero
vanish in the limit after summation, by \eqref{eq:zeros}. This step
uses the conditional mean outside $l_0$ before taking absolute values.

\subsection{The pole pair}
For the two poles recombine the sign pieces. The characters are
trivial and the Ramanujan sums are even. At fixed $r$ the count
\eqref{eq:count} with partial summation permits replacing the
weighted average of each $h_{jk,r}$ by its average on $\Gamma_r$
times the total weight. This is valid after summing $j,k$, since
the majorant in Lemma~\ref{lem:coeff} is absolutely summable even
with the cutoffs removed at fixed $r$. Also all norms at fixed
level are equivalent.

If $r\nmid m$, the average on $\Gamma_r$ vanishes. Indeed
$\Gamma_r$ contains the kernel of reduction to $G_{(m,r)}$,
and a nonzero invariant vector for this normal kernel would force
descent of an irreducible constituent to that lower level.
Summing the remaining components with $r\mid m$ amounts to conditional
expectation modulo $m$. Only the class $A$ contributes.
At $p\mid m$ the local sum is $(1+1/(p-1))^2$. At $p\nmid m$
it is
$$
\left(\frac p{p-1}\right)^2
\frac{(p-1)^2-\mathbf1_{p\nmid u_1u_2}}{p^2-1},
$$
since $1-c_p(x)/(p-1)$ equals $p/(p-1)$ on units and zero
otherwise. This gives $C_m M_A$ before normalization.
First send $T$ to infinity and then $R_0$ to infinity in
\eqref{eq:tail}. Equation~\eqref{eq:replace} now gives
\eqref{eq:shell}.

\subsection{From annuli to balls}
Fix the good class $A$. A nonnegative radial smooth weight
$W(x)=w(\|x\|)$ supported at positive radii has
$$
M_A=(1+o(1))\frac{c_\Gamma}{|\Gamma_m|}T^{2\delta}
\int_0^\infty w(u)\,2\delta u^{2\delta-1}\,du
$$
if the integral is positive. On its support both prime logarithms
are $\log T+O(1)$ by \eqref{eq:size}. Approximate
$\mathbf1_{(1/2,1]}$ from above and below by nonnegative smooth
functions supported in a fixed interval inside $(0,\infty)$.
The limiting measure has no atoms. Equation~\eqref{eq:shell} and
positivity give
\begin{equation}\label{eq:annulus}
\pi_A(T)-\pi_A(T/2)
=(1+o(1))\frac{C_m c_\Gamma}{|\Gamma_m|}(1-2^{-2\delta})
\frac{T^{2\delta}}{(\log T)^2},
\end{equation}
where the subscript denotes the class restriction.
On a class that is not good, some prime dividing $m$ divides
one value. By \eqref{eq:size} this precludes simultaneous
primality for large norm.

Sum \eqref{eq:annulus} at radii $T2^{-j}\ge\sqrt T$.
After normalization by $T^{2\delta}/(\log T)^2$, the $j$-th term
is bounded by $C2^{-2j\delta}$ since the logarithm is at least
$(\log T)/2$. The remaining ball contributes $O(T^\delta)$ before
normalization. Dominated convergence sums the geometric series.
Summing over good classes proves the asymptotic in
Theorem~\ref{thm:prime}.

\subsection{Algebraic exceptional sets}
Injectivity and $2\delta>1$ already give Zariski density of the
prime rows, since a fixed proper plane curve has $O(T)$ integral
points in a box of side $O(T)$ by slicing. For the matrix assertion
fix a proper algebraic subset $Y$ of $\SL_2$. For the integral
points in $Y$ it suffices to use a nonzero integral polynomial
modulo the determinant relation. Indeed choose one defining
polynomial with nonzero restriction, expand its finitely many
coefficients in a rational basis of their span, and clear
denominators in a nonvanishing component. For all sufficiently
large primes $p$ the reduction cuts out $O_Y(p^2)$ points of $G_p$.
On the chart with nonzero upper left entry, eliminate the lower
right entry and clear denominators. A nonzero polynomial in three
variables has at most its degree times $p^2$ zeros by induction
on the number of variables. The omitted chart has $O(p^2)$ points.

Fix such a $p\nmid m$. Apply the class count just proved with
$mp$ instead of $m$. The possible lifts in $G_p$ are unrestricted
before imposing primality. The number with both values units
is $p((p-1)^2-\mathbf1_{p\nmid u_1u_2})$, by counting the primitive rows and
their fibers. The asymptotic is identical for each good lift.
The upper limiting proportion of prime matrices in $Y$ is thus
$O_Y(1/p)$. Let $p$ tend to infinity after taking this limit.
Finally, failure of \eqref{eq:admiss} at some level forces one
value on a prime row to equal a signed prime divisor of
that level. By \eqref{eq:size} this happens only finitely often.
This proves Theorem~\ref{thm:prime}.

In the terminology of \cite[Conjecture~1.4]{BGS10}, the saturation
number for $g\mapsto F_1(g)F_2(g)$ on these admissible groups is two.
The upper bound follows from the matrix assertion. With at most
one prime factor counted with multiplicity, a nonzero product
requires a form equal to $\pm1$, a proper algebraic condition.
The forms give distinct prime ideals in the rational coordinate ring of $\SL_2$. Indeed,
rational changes of basis reduce each fiber to one prescribed matrix
entry in $\SL_2$. If this entry is nonzero one can solve for the
opposite entry. If it is zero the two other entries have fixed nonzero
product. Both fibers are integral, and independence of $v_1,v_2$
distinguishes them.

\section{Continued fractions}\label{sec:cf}
\subsection{The word count at fixed levels}
Let $\mathcal G$ consist of all even words in the matrices
$$
g_a=\begin{pmatrix}0&1\\1&a\end{pmatrix},\quad 1\le a\le A ,
$$
including the identity. We use $A\ge2$. The bottom row determines
an even word uniquely. In fact $(x,1)g_a=(x+a)(1/(x+a),1)$, so
the ratio in the bottom row has the reversed digit expansion.
The two possible finite positive digit expansions of a rational
in $(0,1)$ have opposite parity. The empty word gives zero.
All entries of a long word are comparable to its norm with
constants depending only on $A$, by the bounded ratios of successive
continuants. For two words the norm of the product is comparable
to the product of the norms. More precisely, denoting the bottom right
entry by $D(g)$, we have $D(g)\le\|g\|\le2D(g)$ and
$D(g)D(h)\le D(gh)\le2D(g)D(h)$. These inequalities follow by
multiplication, since the bottom right entry is maximal.

We use \cite[Theorems~1 and 2]{MOW} at modulus one, giving
$\#\{g\in\mathcal G:\|g\|\le T\}=(c+o(1))T^{2\delta_A}$.
Here we establish, for each fixed $x\in[0,1]$, every fixed $l$
and each $B\in G_l$, the estimate
\begin{equation}\label{eq:fixedCF}
\#\{g\in\mathcal G:D_x(g)\le T,\ g\bmod l=B\}
=(c_{A,x}+o(1))T^{2\delta_A}/|G_l|,\quad
D_x(g)=((x,1)g)_2 ,
\end{equation}
with $c_{A,x}>0$. The modulus may contain arbitrary small primes.
For the fixed initial words needed below, the residue proportions
also follow from Hensley's matrix equidistribution \cite[Theorem~1]{Hensley}.
One may pass to a multiple of three to distinguish the two determinant
signs, condition on parity and project back. We give the argument for
general real $x$, to use the same normalization for all the initial rows.

On the disk algebra of $|z-1/2|<3/5$ with values in functions on $G_l$
use the operator
$$
\mathcal L_s F(z,h)=\sum_{a,b=1}^A[1+b(z+a)]^{-2s}
F\left(\frac{z+a}{1+b(z+a)},hg_a g_b\right).
$$
It is compact and holomorphic in $s$. The images of the closed
disk lie in $|z-1/2|\le1/2$, as seen by taking the reciprocal
$b+1/(z+a)$, and the logarithm in the weight is taken on the
right half-plane. A word has weight $D_z(g)^{-2s}$ by multiplication
on real inputs and analytic continuation. Products of pairs generate
$G_l$ as a semigroup. In this finite group one can use inverses,
and comparing adjacent digits on either side gives the two elementary
unit shears. Indeed $g_a g_b$ is the lower shear of parameter $a$
times the upper shear of parameter $b$. The two unit shears generate
$G_l$ by elementary operations over each local ring and the Chinese
remainder theorem.

For $\sigma=\operatorname{Re}s>\delta_A$ the iterates are summable
in operator norm locally uniformly since $|D_z(g)|\sim\|g\|$ on
this disk. Indeed $D_z(g)=g_{12}z+g_{22}$ with
$0\le g_{12}\le g_{22}$. For real $\sigma$ let
$H_\sigma=\sum_{j\ge0}\mathcal L_\sigma^j1$, independent of $h$.
The norm count implies $H_\sigma(0)\to\infty$ as
$\sigma\downarrow\delta_A$. The functions $H_\sigma/H_\sigma(0)$
are bounded on the closed disk and bounded below on the real unit
interval near this limit. Compactness and
$H_\sigma=1+\mathcal L_\sigma H_\sigma$ give a convergent subsequence
of these normalized functions, with limit $H$ satisfying
$\mathcal L_{\delta_A}H=H$.

Suppose $\mathcal L_{\delta_A+it}F=F\ne0$. At a maximum of $|F/H|$
on the real interval and the finite group, equality in the triangle
inequality propagates the maximum to every successor. For an even
word $g$, writing $T_g x=((x,1)g)_1/D_x(g)$, one has
$$
(F/H)(T_g x,hg)=D_x(g)^{2it}(F/H)(x,h).
$$
Take powers of $g_1^2$ and $g_2^2$ that return the group coordinate
to its starting value. Repeating either return word and passing to
the limit gives a maximum at its real fixed point. Applying the
same equality at the fixed points shows that both
$t\log((1+\sqrt5)/2)$ and $t\log(1+\sqrt2)$ belong to $\pi\Q$.
The logarithms have irrational ratio, since the quadratic fields
intersect in $\Q$ and no nonzero power of either unit is rational
by conjugation. Thus $t=0$.

At $t=0$ repeat a return word whose fixed point differs from the
initial maximizing point. The successive points are distinct by
injectivity and strict contraction. The identity theorem gives
a constant ratio at this group coordinate, and reachability gives
the same constant throughout. No Jordan chain is possible because
after conjugation by $H$ on the real interval the operator is
Markov and its powers are bounded there. Restrictions to the real
interval are injective.

For completeness, let $\nu$ be a stationary probability on $[0,1]$
for the scalar Markov operator $f\mapsto H^{-1}\mathcal L_{\delta_A}(Hf)$.
It exists by taking weak limits of Ces\`aro averages of the iterates
of a point mass, since the operator preserves continuity. Right
multiplication preserves uniform measure on $G_l$. Thus
$$
\ell(F)=\int_0^1\frac{1}{|G_l|}\sum_{h\in G_l}
\frac{F(x,h)}{H(x)}\,d\nu(x)
$$
is a left eigenfunctional with $\ell(H)=1$. The derivative of the
simple eigenvalue branch at $\delta_A$ equals
$\ell(\mathcal L'_{\delta_A}H)\le-2\log 2$, since
$\log D_x(g_ag_b)\ge\log 2$. Analytic Fredholm theory applies by
compactness and invertibility of $I-\mathcal L_s$ for
$\operatorname{Re}s>\delta_A$. Hence
$$
\sum_{g\equiv B\bmod l}D_x(g)^{-2s}
=\left((I-\mathcal L_s)^{-1}\mathbf1_B\right)(x,I)
$$
has a simple pole at $\delta_A$ of residue
$H(x)\ell(\mathbf1_B)/(-\ell(\mathcal L'_{\delta_A}H))$ and no other
poles on this vertical line. Here $\mathbf1_B$ is the group class
indicator. The residue is positive and constant in $B$. The
Laplace--Stieltjes form of the Wiener--Ikehara theorem applies to
the positive locally finite measure with one unit atom at
$2\log D_x(g)$ per such word. It gives \eqref{eq:fixedCF}, with
$c_{A,x}/|G_l|$ equal to the residue divided by $\delta_A$.
Summing over $B$ shows that $c_{A,x}$ is independent of $l$.

\subsection{Transferring the estimates to words}
For a canonical finite fraction read the digits in reverse order.
Fix the first digit of the reversed word for odd length, and its
first two digits for even length. The initial reversed digit must
be at least two. The rest is an arbitrary even word $g$. Thus the
numerator and denominator are the two entries of $b_0g$ for one
of finitely many primitive positive rows $b_0$ obtained from the
fixed prefixes. These branches are disjoint and each row map
is injective by uniqueness of the canonical expansion. The denominator
is a fixed multiple of $D_x(g)$, with $x$ the ratio of the entries
of $b_0$. Equation~\eqref{eq:fixedCF} yields the asserted count
$D_A(T)$. Both entries of each large row are comparable to the norm.
Consequently a smooth shell in denominator order can be multiplied
by a fixed compact matrix cutoff as before.

We detail the changes needed for the prime count. First replace the
geodesic cut of Lemma~\ref{lem:blocks} by a cut at even word boundaries.
Appending a pair multiplies $D$ by a factor
between two and a fixed constant. At a prefix scale $X$ sum
$$
\chi(D(v)/X)-\chi(D(vg_ag_b)/X)
$$
over all proper even prefixes $v$, with $g_ag_b$ the following
pair. Here $\chi$ is smooth and nonincreasing, one on $[0,1]$
and zero on $[2,\infty)$. Let $C_A'=1+A(A+1)$ be the upper
bound for the ratio after appending a pair. Every nonzero term
has $X/C_A'<D(v)<2X$. The sum telescopes to one because the
first value is one and the final value is zero when the first
and last scales are large enough. Taking adjacent cut scales
in ratio greater than $2C_A'$ orders the cuts strictly. The block norms
are comparable to the specified scales by the product bounds.
Fix the first digit pair of each subsequent block. These are
finitely many choices and the cutoffs then depend smoothly on
the normalized blocks with bounded derivatives. Hence the same
separation applies. For \eqref{eq:five} bounded conductors can
be treated trivially.

Second, the four entries of a large relative matrix
$w^{-1}w'$ from comparable shells again have comparable moduli.
Remove the longest common prefix, leaving $u,v$ with comparable
norms. For a large relative matrix both remaining words are long
and their first digits differ. The column ratios of each word
are continued fractions starting with its first digit. For a
long word the tail following this digit lies between $1/(A+1)$
and $(A+1)/(A+2)$. The resulting intervals of ratios for distinct
first digits are a fixed distance apart. Thus every determinant
between a column of $u$ and one of $v$ has modulus comparable to
$\|u\|\|v\|$. These give exactly the entries up to signs.
This proves the required size bounds in Proposition~\ref{prop:fourier}.
For the coordinate pair there is no change of group by conjugation.

Third, relative matrices in Lemma~\ref{lem:conductorblock} can
now be parabolic. For trace two write $D=I+rE$. A nonzero integral
nilpotent $E$ has the form
$$
j\binom uv(-v,u),\quad (u,v)=1,\quad j\in\Z\setminus\{0\},
$$
since its image and kernel coincide.
For $\|D\|\le K$ these contribute
$O((K/r)\log(2K))$ choices by summing over primitive directions,
since $\|E\|=|j|(u^2+v^2)$.
The reciprocal norm sum up to $K\ll r^3$ is $O_\varepsilon(r^\varepsilon)$.
Trace $-2$ requires $r\mid 2$ by the trace congruence.
In this argument the sum over relative matrices is over all possible
integral $D$ of determinant one, irrespective of semigroup membership.
We only need the bound at scales up to $r^{3/2}$.
The rest of Proposition~\ref{prop:row} uses the injective fixed
prefix row and is unchanged.

Finally the limiting image at every fixed level is the full group
by \eqref{eq:fixedCF}. Use $V=I$, $u_1=u_2=0$ and $m=6$.
Summing over good classes gives a factor
$(1-p^{-2})^{-1}$ also at $2$ and $3$. The product is $\zeta(2)$.
The same smooth approximation and dyadic summation now prove
Theorem~\ref{thm:cf} subject to the dimension threshold.

\subsection{Checking the alphabet threshold}
We finish the numerical part of Theorem~\ref{thm:cf} with a rational
certificate. For $s=0.998$ consider the one-digit operator
$L_s h(x)=\sum_{a=1}^A(a+x)^{-2s}h(1/(a+x))$ on $[0,1]$.
For finite $A$ we have $\delta_A<1$. Indeed $h_0(x)=1/(1+x)$
satisfies $L_1 h_0/h_0=1-(1+x)/(A+1+x)\le1-1/(A+2)$,
so the even-word series converges at one and even slightly below.
For the lower bound it suffices to show $L_s h\ge h$ for a strictly positive bounded
continuous $h$ when $A=310$. Indeed this persists as digits
are added. Iterating at even times would contradict convergence
of the norm series if $\delta_A<s$.
Set
\begin{align*}
p(x)&=10^{-6}(1994x-3680x^2+2976x^3-1792x^4+512x^5),\\
h(x)&=(1+p(x))/(1+x),\quad G(x)=L_s h(x)-h(x).
\end{align*}
On the unit interval $|p|<0.011$, $|p'|<0.029$ and
$|p''|<0.057$ by summing the coefficients in absolute value.
Writing $S(y)=y^{1/250}(1+p(1/y))-1$, we have
$$
G(x)=-\frac1{311+x}-\frac{p(x)}{1+x}
+\sum_{a=1}^{310}\frac{S(a+x)}{(a+x)(a+1+x)} .
$$
On $[1,311]$ direct differentiation and $y^{1/250}<1.024$
give $|S|<0.036$, $|S'|<0.035$, $|S''|<0.124$.
For $z=1/(y(y+1))$, $|z'|\le2z$ and $|z''|\le6z$.
Summing $z(a+x)$ gives at most one, so $\|G''\|_\infty<1$.
Indeed, with $\alpha=1/250$, one may bound $|S''|$ by
$$
1.024\left(\alpha(1-\alpha)1.011+(2+2\alpha)0.029+0.057\right)<0.124 .
$$
The resulting bound on the second derivative of $G$ is
$$
2/311^3+0.057+2(0.029)+2(0.011)+0.124+4(0.035)+6(0.036)<1 .
$$
The error of linear interpolation with mesh $1/256$ is at most
$1/(8\cdot256^2)$.

Here are the full integer operations for the lower bound on the grid.
All divisions written as \texttt{//} round toward minus infinity.
The polynomial evaluation is
$H(a,b)=10^6 b^5(1+p(a/b))$. For a grid point $x=i/N$ and
$a=dN+i$, the $d$-th summand of $L_s h(x)$ is
$$
(a/N)^{1/250}\,\frac{N^2H(N,a)}{10^6a^6(a+N)} .
$$
The six-term odd series used in \texttt{loglo} bounds
$M\log(a/b)$ from below for $1\le a/b\le2$. This follows from the positive
series for $2\operatorname{arctanh}((a-b)/(a+b))$. The cubic exponential
series is also a lower bound at nonnegative arguments. With
$N=256$ and $M=10^{12}$ the computed minimum of lower bounds for
$M G(i/N)$ is $5596399$, greater than $M/(8N^2)$.
\par\smallskip
\noindent\begin{minipage}{\linewidth}
\small
\begin{verbatim}
N, M = 256, 10**12
c = (0,1994,-3680,2976,-1792,512)
def H(a,b):
    return 10**6*b**5 + sum(c[j]*a**j*b**(5-j) for j in range(6))
def loglo(a,b):
    return sum(2*M*(a-b)**j//(j*(a+b)**j) for j in range(1,12,2))
def lower(i):
    v = -M*H(i,N)//(10**6*N**4*(i+N))
    for d in range(1,311):
        a = d*N+i
        k = (a//N).bit_length()-1
        u = (k*loglo(2,1)+loglo(a,N*2**k))//250
        w = M+u+u*u//(2*M)+u**3//(6*M*M)
        v += w*H(N,a)*N*N//(10**6*a**6*(a+N))
    return v
assert min(lower(i) for i in range(N+1)) == 5596399
\end{verbatim}
\end{minipage}
\par\smallskip
Thus $G>0$. The threshold is sufficient for the argument and
does not assert a failure of the prime asymptotic below it.

\section{Prime convergents}\label{sec:infinite}
We prove Theorem~\ref{thm:infinite}. The asymptotic count for a fixed
prefix will give the number of descendants of each chosen cylinder.
To estimate how many of them pass through an intermediate cylinder,
we need an upper bound uniform in the prefix.

\subsection{Fixed prefixes and a uniform upper bound}
Let $B$ be the reversed matrix of any fixed even prefix, possibly
empty. Append an even word with reversed matrix $g$. For
$T\le D(g)\le3T/2$ the number of such extensions with both entries
of $e_2gB$ prime is
\begin{equation}\label{eq:prefix}
(c_*+o_B(1))\,T^{2\delta_A}/(\log T)^2
\end{equation}
with $c_*>0$ independent of $B$, where $e_2=(0,1)$.
Indeed use the preceding proof with $b_0=e_2$ and multiply the
right factors in the two-block argument by $B$.
Their norms are still comparable to $Y$, with constants depending
on $B$. After removing a common prefix, each new column is a
nonnegative combination of the two old columns. Their ratios
stay in the separated intervals used above, so the relative
matrices satisfy the required bounds. The averaging in
Proposition~\ref{prop:row} still uses the row $e_2$
on the first block, with $V=B$ on the last block. All local
densities are unchanged. The cutoff involves just $D(g)$,
so the leading constant is independent of $B$. In the notation of
\eqref{eq:fixedCF} it equals
$\zeta(2)c_{A,0}((3/2)^{2\delta_A}-1)$. Only the threshold beyond
which a given relative error holds may depend on $B$. Any prefix can
first be extended to even length, and \eqref{eq:prefix} then gives
arbitrarily long successful extensions. The cylinders are relatively
open, proving the dense $G_\delta$ assertion by the Baire theorem.

We also require an upper bound uniform in a varying prefix.
For primitive $b\in\Z^2$ and $V\in\mathrm{GL}_2(\Z)$, the number
of $g\in\mathcal G$ with $\|g\|\le Y$ for which neither entry of
$bgV$ has a prime divisor $\le Y^\xi$ outside a fixed finite set
is
\begin{equation}\label{eq:sieve}
O_A(Y^{2\delta_A}/\log^2Y)
\end{equation}
for some $\xi>0$ depending only on $A$, where the excluded primes
are chosen below. This estimate is uniform in $b,V$.

To verify \eqref{eq:sieve}, use \cite[Theorem~11]{MOW} with constant
test function one. This gives the count in each class modulo $l$
equal to the total divided by $|G_l|$ up to
$O_A(l^C Y^{2\delta_A-\eta})$ for some $C,\eta>0$ and $(l,Q_0)=1$.
Fix the last digit pair as the terminal word $\gamma_0$. For a
desired class $C_0$ take $R=Y/\|\gamma_0\|$ and
$\xi=C_0\gamma_0^{-1}$ in the notation of that theorem, then sum
over those finitely many pairs. The reduced word restriction there is
automatic for the continued fraction semigroup. The same
sum at modulus one determines the leading coefficient. The empty word
and any omitted words of a single pair cost $O_A(1)$, absorbed by
decreasing $\eta$ if necessary. We omit primes
dividing $2Q_0$. At each remaining prime $p$, the density for the
product of the two entries to vanish is $g(p)=2/(p+1)$ by counting
primitive rows. At square-free level $l$ multiply these densities,
at a cost of $O_A(l^{C+3}Y^{2\delta_A-\eta})$ in the count.

Here are details of the upper sieve. Use square-free indices coprime
to $2Q_0$ up to $z=Y^\xi$, and let $h$ be multiplicative on them
with $h(p)=g(p)/(1-g(p))$. For real weights $\lambda_d$ with
$\lambda_1=1$ majorize the sifted indicator at an integer $n$ by
$(\sum_{d\mid n}\lambda_d)^2$. The main quadratic form satisfies
$$
\sum_{d,e}\lambda_d\lambda_e g([d,e])
=\sum_{r\le z}\frac{y_r^2}{h(r)},\quad
y_r=\sum_{r\mid d}\lambda_d g(d).
$$
This follows by expanding $1/g((d,e))$ over common divisors.
Choose $y_r=\mu(r)h(r)/\sum_{s\le z}h(s)$.
Inversion gives $\lambda_1=1$ and $|\lambda_d|\le1/g(d)\le d$.
The denominator is $\gg_A\log^2 z$. Indeed the Euler product
of $1+h(p)$ up to $z^{1/10}$ has this order by Mertens' theorem,
and under its normalized weights the mean of $\log s$ is
$\sum_{p\le z^{1/10}}g(p)\log p\le(1/5+o(1))\log z$.
At least a fixed fraction remains after truncation at $z$.
The total error is $O_A(z^{2(C+3)+4}Y^{2\delta_A-\eta})$,
which proves \eqref{eq:sieve} for
$0<\xi<\min(1,\eta/(2(C+3)+4))$.

\subsection{Cylinder estimates}
For the upper measure bound, split the denominators into
$[2^j,2^{j+1})$. On this shell the numerator is comparable to
$2^j$ with constants depending on $A$. Use \eqref{eq:sieve} with
$V=I$ and remove one initial reversed digit in the odd case,
absorbing it into $b$. Thus there are $O_A(2^{2j\delta_A}/j^2)$
successful words. Their cylinders have lengths $O(2^{-2j})$.
The $\delta_A$-dimensional cost of the tail is bounded by a constant
times $\sum_{j\ge J}j^{-2}$, proving zero measure.

Fix $0<s<\delta_A$. Starting with the empty prefix, at stage $j$
choose one common $T_j$ large enough that every one of the finitely
many current cylinders has at least
$(c_*/2)T_j^{2\delta_A}/\log^2 T_j$ extensions in
\eqref{eq:prefix}. Retain all these extensions and divide the
mass of each parent equally. No such extension is a proper prefix
of another, since two additional digits at least double the
denominator of the extension itself.

Consider an intermediate prefix inside a stage before the next
retained extension is completed. Let $U$ be the reversed matrix
of the additional digits so far, and $R=D(U)$. To complete this
prefix, the remaining reversed matrix has norm $O_A(T_j/R)$.
Use \eqref{eq:sieve} on the remaining letters with right factor
$UB$, absorbing a single digit into the initial row in the odd
case. The two final primes are $\gg_A T_j$ since $B$ is empty or
a positive integral word. For $R\le T_j^{1/2}$ the sieve therefore
bounds the conditional mass by $O_A(R^{-2\delta_A})$.
For $R>T_j^{1/2}$ the ordinary ball count gives
$O_A(R^{-2\delta_A}\log^2 T_j)=O_{A,s}(R^{-2s})$.

Each complete extension has conditional mass at most
$2c_*^{-1}T_j^{-2\delta_A}\log^2 T_j$, which we require to be at
most $(3T_j)^{-2s}$ by increasing the stage scale in advance.
Since $D(gh)\le2D(g)D(h)$, multiplying across completed stages
and one intermediate prefix gives mass $O_{A,s}(D^{-2s})$
for every cylinder of denominator $D$. Indeed, if $D_0$ is the
denominator of a completed prefix, then the next completed denominator
is at most $3T_jD_0$. The bound with constant one thus propagates
through all completed stages. For an intermediate prefix we have
$D\le2RD_0$, and only this final estimate incurs a constant.
Ordinary continued fraction
cylinders have lengths between $1/(2D^2)$ and $1/D^2$.
Ratios of child to parent lengths are bounded below in terms of $A$.
Stop each branch when its cylinder first has length at most a given
scale. These intervals have comparable lengths and disjoint interiors,
so an interval of that scale meets only boundedly many of them.
The resulting probability on $\mathcal P_A$ is an $s$-Frostman
measure. Letting $s$ increase to $\delta_A$ proves the theorem.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}